\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Every hyperbolic polynomial is a section of a homogeneous hyperbolic polynomial},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title{Every hyperbolic polynomial is a section\\ of a homogeneous hyperbolic polynomial}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(P\) be a polynomial in \(n\) variables with complex coefficients and the principal part \(P_m\). In the sense of G\aa rding \(P\) is hyperbolic with respect to \(N\in\RR^n\) if \(P_m(N)\ne0\) and the imaginary parts of the zeros of \(t\mapsto P(\xi+tN)\) are bounded for \(\xi\in\RR^n\). We prove that this is the case if and only if \(P(\xi)=c\,h(\xi,1,i)\), where \(c\in\CC\setminus\{0\}\) and \(h\) is a homogeneous polynomial in \(n+2\) variables that has real coefficients and is hyperbolic with respect to \((N,0,0)\). Then \(P_m(\xi)=c\,h(\xi,0,0)\). Several theorems on the terms of lower order follow in a few lines from the elementary properties of \(h\): Svensson's theorem that they are weaker than \(P_m\), here with explicit constants, the theorem of A.~Lax and H\"ormander on their zeros, and the theorem of Atiyah, Bott and G\aa rding that the localizations of \(P\) are hyperbolic. We also show: if \(P_m\) is hyperbolic, then \(P\) is hyperbolic if and only if the distance between the zeros of \(t\mapsto P(\xi+tN)\) and of \(t\mapsto P_m(\xi+tN)\) is bounded for \(\xi\in\RR^n\).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The theorem}

Let \(P=\sum_{j=0}^mP_j\) be a polynomial of degree \(m\ge1\) in \(n\) variables with complex coefficients, where \(P_j\) is homogeneous of degree \(j\), and let \(N\in\RR^n\setminus\{0\}\). Following G\aa rding \cite{Gar51} we call \(P\) \emph{hyperbolic with respect to \(N\)} if \(P_m(N)\ne0\) and if there is a number \(A\) such that
\begin{equation}\label{e:hyperbolic}
|\im t|\le A\quad\text{for all }t\in\CC\text{ and }\xi\in\RR^n\text{ with }P(\xi+tN)=0 .
\end{equation}
(G\aa rding requires only a lower bound for \(\im t\), and this is equivalent \cite[Lemma~2.2]{Gar51}, \cite[Theorem~12.4.1]{HorII}. The proof of Theorem~\ref{thm:main} uses only the lower bound, and so it gives the equivalence, too.) These are the polynomials for which the Cauchy problem for the operator \(P(D)\) with data on the plane \(\langle x,N\rangle=0\) is well posed. If \(P\) is homogeneous, then we can take \(A=0\): all zeros of \(t\mapsto P(\xi+tN)\) are real, and \(P/P(N)\) has real coefficients. If \(P\) is hyperbolic with respect to \(N\), then so is \(P_m\) \cite[Theorems~12.4.2 and 12.4.3]{HorII}. For homogeneous hyperbolic polynomials there is a simple theory with short proofs \cite{Gar59}. The following theorem reduces the general case to it.

\begin{theorem}\label{thm:main}
Let \(P\) be a polynomial of degree \(m\ge1\) in \(n\) variables with \(P_m(N)=1\). It is hyperbolic with respect to \(N\) if and only if there is a homogeneous polynomial \(h\) of degree \(m\) in \(n+2\) variables with real coefficients that is hyperbolic with respect to \((N,0,0)\) such that
\begin{equation}\label{e:section}
P(\xi)=h(\xi,1,i)\qquad(\xi\in\CC^n) .
\end{equation}
In this case
\begin{equation}\label{e:sectionparts}
\sum_{j=0}^ms^{m-j}P_j(\xi)=h(\xi,s,is)\qquad(\xi\in\CC^n,\ s\in\CC) .
\end{equation}
In particular \(P_m(\xi)=h(\xi,0,0)\).
\end{theorem}

The idea of the proof is as follows. The polynomial \(p(\xi,s)=\sum_js^{m-j}P_j(\xi)\) is homogeneous, but in general it has complex coefficients and is not hyperbolic. After a translation the zeros of \(t\mapsto p(\xi+tN,s)\) lie in \(\im t\ge0\) for real \(s>0\) and in \(\im t\le0\) for \(s<0\). We write \(p=a+isb\) with real polynomials \(a\) and \(b\). By the theorem of Hermite and Biehler the zeros of \(a\) and \(b\) in the direction \(N\) are real, and they separate each other in the same order for \(s>0\) and for \(s<0\). Therefore \(a+yb\) has only real zeros for every real \(y\), and for \(y=is\) this polynomial is \(p\).

\begin{example}\label{ex:system}
Let \(P(\xi)=\det\bigl(\sum_j\xi_jA_j+B\bigr)\) with Hermitian matrices \(A_j\) and an arbitrary matrix \(B\), and let \(\sum_jN_jA_j\) be the unit matrix. This is the polynomial of a symmetric hyperbolic system of the first order. We write \(B=B_1+iB_2\) with Hermitian matrices \(B_1\) and \(B_2\). Then
\[
P(\xi)=h(\xi,1,i),\qquad h(\xi,s,y)=\det\Bigl(\sum_j\xi_jA_j+sB_1+yB_2\Bigr) .
\]
For real \((\xi,s,y)\) the zeros of \(t\mapsto h(\xi+tN,s,y)\) are the eigenvalues of a Hermitian matrix with the opposite sign. So \(h\) is hyperbolic with respect to \((N,0,0)\). Theorem~\ref{thm:main} says that for every hyperbolic polynomial there is a substitute for the decomposition \(B=B_1+iB_2\).
\end{example}

\begin{example}\label{ex:damped}
For the damped wave equation we have \(P(\tau,\xi)=\tau^2-|\xi|^2-2i\gamma\tau\) with \(\gamma\in\RR\), and we can take \(h(\tau,\xi,s,y)=(\tau-\gamma y)^2-|\xi|^2-\gamma^2y^2\).
\end{example}

The polynomial \(h\) is not uniquely determined by \(P\). The difference of two such polynomials is a multiple of \(s^2+y^2\), because by \eqref{e:sectionparts} it is \(0\) for \(y=\pm is\). If all numbers \(t\) in \eqref{e:hyperbolic} are real, then \(P\) has real coefficients, and \(s^mP(\xi/s)\) is a homogeneous hyperbolic polynomial. In this case one new variable is enough. In general two are necessary, also if we allow complex values. For example, let \(n=1\) and \(P(\tau)=(\tau+1)(\tau+2i)\). If we had \(P(\tau)=h_1(\tau,z)\) with a homogeneous polynomial \(h_1\) with real coefficients and \(z\in\CC\), then \((1+2i)/z\) and \(2i/z^2\) would be real, and this is not possible. More than two new variables are never necessary, because for a homogeneous polynomial \(h_1\) with real coefficients in \(n+k\) variables and \(z\in\CC^k\) we have \(h_1(\xi,z)=h(\xi,1,i)\) with \(h(\xi,s,y)=h_1(\xi,s\re z+y\im z)\).

\subsection{Terms of lower order}

Let \(P_m\) be a homogeneous polynomial that is hyperbolic with respect to \(N\). For which polynomials \(P\) with this principal part is \(P\) hyperbolic? G\aa rding \cite[p.~50, footnote]{Gar51} and H\"ormander (see \cite[p.~XX.1]{Ron71}) conjectured an answer, and Svensson \cite{Sve70} proved it: this is so if and only if the quotients \(P_j(\xi+iN)/P_m(\xi+iN)\) are bounded for \(\xi\in\RR^n\). In the language of H\"ormander this means that the \(P_j\) are weaker than \(P_m\) \cite[Theorem~12.4.6]{HorII}. The difficult part is the necessity. The proofs of Svensson and in \cite{HorII} use the theorem of Tarski and Seidenberg and power series. M\"unster \cite{Mun78} gave an elementary proof with Hurwitz's theorem and an induction on the degree. These proofs are indirect and do not give explicit constants. For \(n=2\) the theorem is due to E.~E. Levi and A.~Lax \cite{LaxA56}, see \cite[p.~180]{HorII}.

Let \(\Gamma(P_m,N)\) be G\aa rding's cone, the connected component of \(N\) in \(\{\theta\in\RR^n:P_m(\theta)\ne0\}\), and let \(\Gamma_h=\Gamma(h,(N,0,0))\) in the situation of Theorem~\ref{thm:main}. The set \(\Gamma(P_m,N)\times\{0\}\times\{0\}\) is connected, and \(h(\theta,0,0)=P_m(\theta)\ne0\) for \(\theta\in\Gamma(P_m,N)\). So this set is contained in \(\Gamma_h\). Hence \(h\) is hyperbolic with respect to \((\theta,0,0)\) for every \(\theta\in\Gamma(P_m,N)\), and by Theorem~\ref{thm:main} for \(P/P_m(\theta)\) the polynomial \(P\) is hyperbolic with respect to \(\theta\). This is a theorem of G\aa rding \cite[Lemma~2.7]{Gar51}, \cite[Corollary~12.4.5]{HorII}. For \(\theta\in\Gamma(P_m,N)\) all zeros of \(t\mapsto P_m(\theta-tN)\) are positive \cite[p.~114]{HorII}. Let \(\lambda(\theta)\) be the smallest one. Then \(\lambda(N)=1\), and \(\lambda\) is a continuous function by (3) in Section~\ref{sec:homogeneous}.

\begin{theorem}\label{thm:lower}
Let \(P\) be hyperbolic with respect to \(N\) and \(P_m(N)=1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Svensson)} Let \(A\) be as in \eqref{e:hyperbolic}, let \(R\) be the largest absolute value of a zero of \(t\mapsto P(tN)\), and let \(\Lambda=R+2(m-1)A\). Then for \(\xi\in\RR^n\), \(\theta\in\Gamma(P_m,N)\) and \(0\le j\le m\)
\begin{equation}\label{e:svensson}
|P_j(\xi+i\theta)|\le\binom mj\Bigl(\frac{\Lambda}{\lambda(\theta)}\Bigr)^{m-j}|P_m(\xi+i\theta)| .
\end{equation}
\item \textup{(A. Lax, H\"ormander)} If \(P_m\) has a zero of the order \(\mu\ge1\) at \(\xi\in\RR^n\setminus\{0\}\), then for \(0\le j<\mu\) the polynomial \(P_{m-j}\) is \(0\) or has a zero of an order \(\ge\mu-j\) at \(\xi\).
\item \textup{(Atiyah, Bott, G\aa rding)} Let \(\xi\) and \(\mu\) be as in \textup{(b)}. The limit
\[
P_\xi(\eta)=\lim_{r\to\infty}r^{\mu-m}P(r\xi+\eta)
\]
exists. It is a polynomial of degree \(\mu\) that is hyperbolic with respect to \(N\), and its principal part is the homogeneous polynomial \(\lim_{\eps\to0}\eps^{-\mu}P_m(\xi+\eps\eta)\).
\end{enumerate}
\end{theorem}

The converse of (a) is elementary. If \(P_m\) is hyperbolic with respect to \(N\) and \(|P_j(\xi+iN)|\le C|P_m(\xi+iN)|\) for all \(\xi\in\RR^n\) and \(j<m\), then for real \(r\) with \(|r|>1+C\)
\[
P(-r(\xi+iN))=(-r)^mP_m(\xi+iN)\Bigl(1+\sum_{j<m}(-r)^{j-m}\frac{P_j(\xi+iN)}{P_m(\xi+iN)}\Bigr)\ne0 .
\]
So \(P(\xi+tN)\ne0\) for \(\xi\in\RR^n\) and \(|\im t|>1+C\), and \(P\) is hyperbolic. For \(P(\xi)=(\xi_1+1)^m\), \(N=(1,0,\dots,0)\), \(\xi=0\) and \(\theta=N\) both sides of \eqref{e:svensson} are equal for all \(j\). The proof of (a) also shows that \(P(\sigma(\xi+iN))\ne0\) for \(\xi\in\RR^n\) and \(\sigma\in\CC\) with \(|\sigma|>\Lambda\). In this form, without the explicit number, G\aa rding \cite[p.~50, footnote]{Gar51} expected the theorem. Part (b) is \cite[Corollary~12.4.9]{HorII}, for \(n=2\) it is due to A.~Lax \cite{LaxA56}, and M\"unster \cite{Mun78a} gave an elementary proof. Part (c) is contained in \cite[Lemma~3.42]{ABG70}.

\begin{theorem}\label{thm:zeros}
Let \(P\) be a polynomial of degree \(m\ge1\) such that \(P_m\) is hyperbolic with respect to \(N\). Then \(P\) is hyperbolic with respect to \(N\) if and only if there is a number \(C\) such that for every \(\xi\in\RR^n\) the zeros \(t_1,\dots,t_m\) of \(t\mapsto P(\xi+tN)\) and the zeros \(t_1^0,\dots,t_m^0\) of \(t\mapsto P_m(\xi+tN)\), counted with their multiplicities, can be numbered in such a way that \(|t_j-t_j^0|\le C\) for all \(j\).
\end{theorem}

Theorem~\ref{thm:main} is closely related to known results on stable polynomials. Let \(f\) and \(g\) be polynomials with real coefficients such that \(f+ig\) has no zeros \(\zeta\) with \(\im\zeta\) in an open convex cone. Then \(f+yg\) has no zeros \((\zeta,y)\) with \(\im\zeta\) in this cone and \(\im y>0\). Borcea and Br\"and\'en \cite[Lemma~2.2]{BoBr10} proved this for the cone of the vectors with positive coordinates, and J\"orgens and Theobald \cite[Theorem~4.1]{JoTh18} for every proper cone; see also Vinnikov and Woerdeman \cite[Theorem~2.1]{ViWo26}. The homogeneous polynomial that belongs to \(f+yg\) is then hyperbolic, as in \cite[Proposition~1.1]{BoBr10}. Since \(P(\zeta-iAN)\ne0\) for \(\im\zeta\in-\Gamma(P_m,N)\) by \cite[Theorem~12.4.4]{HorII}, the necessity in Theorem~\ref{thm:main} can also be derived from these results. We have not found Theorem~\ref{thm:main} or its application to the terms of lower order in the literature. Volevich and Radkevich \cite[Section~2]{VoRa04} use the theorem of Hermite and Biehler for hyperbolic polynomials with terms of lower order that are alternately real and imaginary, and Wakabayashi \cite[pp.~24 and 26]{Wak86} uses it for polynomials whose coefficients depend on parameters. If \(\xi\) moves on a line, then the necessity in Theorem~\ref{thm:zeros} is contained in \cite[Lemma~3.27]{ABG70}. We know no source for the uniform statement. It can also be derived from Svensson's theorem with the theorem of Rouch\'e.

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new results have not yet been reviewed and understood in full by a human reader.

\section{Homogeneous hyperbolic polynomials}\label{sec:homogeneous}

We collect what we need. Let \(h\) be a homogeneous polynomial of degree \(m\) in \(k\) variables that is hyperbolic with respect to \(M\in\RR^k\), and let \(\Gamma=\Gamma(h,M)\).

(1) \emph{\(\Gamma\) is an open convex cone, and \(h(X+iY)\ne0\) for \(X\in\RR^k\) and \(Y\in\Gamma\cup(-\Gamma)\)} \cite[Theorems~1 and~2]{Gar59}, \cite[Theorem~12.4.4]{HorII}.

(2) \emph{Let \(X\in\RR^k\), and let \(h\) have a zero of the order \(\mu\) at \(X\). Then the homogeneous polynomial \(h_X(Y)=\lim_{\eps\to0}\eps^{-\mu}h(X+\eps Y)\) of degree \(\mu\) is hyperbolic with respect to \(M\), and \(t\mapsto h(X+tM)\) has a zero of the order \(\mu\) at \(t=0\).} For \(h_X\) is the first term of the Taylor expansion of \(h\) at \(X\), and it is not the zero polynomial. The polynomials \(Y\mapsto h(X+\eps Y)\) with \(\eps>0\) have no zeros in the connected open set of all \(Y\in\CC^k\) with \(\im Y\in\Gamma\). By Hurwitz's theorem their limit \(h_X\) has none either. So \(h_X(M)=i^{-\mu}h_X(iM)\ne0\), and \(h_X(X'+tM)\ne0\) for \(X'\in\RR^k\) and \(\im t>0\). If we replace \(M\) by \(-M\), then we see that this is also true for \(\im t<0\).

(3) \emph{Let \(h(M)=1\), and let \(\lambda_1(X)\le\dots\le\lambda_m(X)\) be the zeros of \(t\mapsto h(tM-X)\). There is a number \(L\) with \(|\lambda_j(X)-\lambda_j(X')|\le L|X-X'|\) for all \(j\) and \(X,X'\in\RR^k\).} For the functions \(\lambda_j\) are monotone: \(\lambda_j(X+Y)\ge\lambda_j(X)\) for \(Y\in\Gamma\) \cite[p.~962]{Gar59}. There is an \(L\) such that \(LM+Y\in\Gamma\) for all \(Y\) with \(|Y|\le1\). Since \(\lambda_j(X+rM)=\lambda_j(X)+r\), it follows that \(\lambda_j(X')+L|X-X'|\ge\lambda_j(X)\).

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{lemma}[Hermite, Biehler]\label{lem:hermite}
Let \(a\) and \(b\) be polynomials in one variable with real coefficients. Let \(a\) have the degree \(m\ge1\) and the leading coefficient \(1\), and let the degree of \(b\) be at most \(m-1\). Suppose that \(a(t)+ib(t)\ne0\) for \(\im t<0\). Then all zeros of \(a\) are real. If \(t_1,\dots,t_k\) are the different zeros, then there are numbers \(c_j\ge0\) with
\begin{equation}\label{e:partialfractions}
\frac{b(t)}{a(t)}=-\sum_{j=1}^k\frac{c_j}{t-t_j},
\end{equation}
and \(-\sum_jc_j\) is the coefficient of \(t^{m-1}\) in \(b\).
\end{lemma}

\begin{proof}
Let \(f=a+ib\) and \(f^*=a-ib\). If \(z_j\) are the zeros of \(f\), then \(\bar z_j\) are the zeros of \(f^*\). We have \(\im z_j\ge0\), and so \(|t-\bar z_j|\le|t-z_j|\) for \(\im t<0\). So the function \(w=f^*/f\) is holomorphic in this half-plane, and \(|w|\le1\). If \(a(t)=0\) for some \(t\) in the half-plane, then \(w(t)=-1\). By the maximum principle \(w\) is constant, but \(w\to1\) for \(t\to\infty\). So \(a\) has no zeros with \(\im t<0\). Its coefficients are real, and therefore its zeros are real. For \(\im t<0\) we have
\begin{equation}\label{e:negative}
\im\frac ba=\im\Bigl(-i\,\frac{1-w}{1+w}\Bigr)=-\frac{1-|w|^2}{|1+w|^2}\le0 .
\end{equation}
Let \(b/a\) have a pole of the order \(l\) at \(t_j\). Then \(b(t)/a(t)=\gamma(t-t_j)^{-l}(1+o(1))\) for \(t\to t_j\) with \(\gamma\in\RR\setminus\{0\}\). For \(t=t_j+\varrho e^{-i\varphi}\) with \(0<\varphi<\pi\) and \(\varrho\to0\) we get \(\gamma\sin(l\varphi)\le0\). Hence \(l=1\) and \(\gamma<0\). Since \(b/a\to0\) for \(t\to\infty\), this function is the sum of its principal parts. The last statement follows from \(a(t)/t^m\to1\) for \(t\to\infty\).
\end{proof}

Let \(P\) be hyperbolic with respect to \(N\) and \(P_m(N)=1\), and let \(A\) be as in \eqref{e:hyperbolic}. Let
\[
p(\xi,s)=\sum_{j=0}^ms^{m-j}P_j(\xi) .
\]
This polynomial is homogeneous of degree \(m\), and \(p(\xi,s)=s^mP(\xi/s)\) for \(s\ne0\). We write \(p(\xi-iAsN,s)=a(\xi,s)+ib_0(\xi,s)\), where \(a\) and \(b_0\) are homogeneous of degree \(m\) and have real coefficients. For \(s=0\) the left side is \(P_m(\xi)\), and \(P_m\) has real coefficients. So \(a(\xi,0)=P_m(\xi)\) and \(b_0(\xi,0)=0\). Hence \(b_0=sb\) with a homogeneous polynomial \(b\) of degree \(m-1\), and
\begin{equation}\label{e:realimaginary}
p(\xi-iAsN,s)=a(\xi,s)+is\,b(\xi,s) .
\end{equation}

\begin{lemma}\label{lem:ab}
Let \(c=-b(N,0)\). For all \((\xi,s)\in\RR^{n+1}\) the zeros of \(t\mapsto a(\xi+tN,s)\) are real. If \(t_1,\dots,t_k\) are the different zeros, then there are numbers \(c_j\ge0\) with \(\sum_jc_j=c\) and
\[
\frac{b(\xi+tN,s)}{a(\xi+tN,s)}=-\sum_{j=1}^k\frac{c_j}{t-t_j} .
\]
\end{lemma}

\begin{proof}
Let \(s\ne0\). If \(p(\xi+tN-iAsN,s)=0\), then \((t-iAs)/s\) is a zero of the polynomial \(t'\mapsto P(\xi/s+t'N)\). The imaginary part of this zero is \((\im t)/s-A\), and by \eqref{e:hyperbolic} it is at least \(-A\). So \(\im t\ge0\) if \(s>0\), and \(\im t\le0\) if \(s<0\). We apply Lemma~\ref{lem:hermite} to the polynomial \(a(\xi+tN,s)+isb(\xi+tN,s)\) in \(t\) if \(s>0\), and to \(a(\xi+tN,s)-isb(\xi+tN,s)\) if \(s<0\). In both cases the second polynomial of the lemma is \(|s|\,b(\xi+tN,s)\). The coefficient of \(t^m\) in \(a(\xi+tN,s)\) is \(a(N,0)=1\), and the coefficient of \(t^{m-1}\) in \(b(\xi+tN,s)\) is \(b(N,0)\). This proves the lemma for \(s\ne0\). For \(s\to0\) it follows that the imaginary part of \(b(\xi+tN,0)/a(\xi+tN,0)\) is at most \(0\) for \(\im t<0\). The zeros of \(a(\xi+tN,0)=P_m(\xi+tN)\) are real. So we get the statement for \(s=0\) from \eqref{e:negative} as in the proof of Lemma~\ref{lem:hermite}.
\end{proof}

Now let
\begin{equation}\label{e:defh}
h(\xi,s,y)=a(\xi+AyN,s)+y\,b(\xi+AyN,s) .
\end{equation}
This is a homogeneous polynomial of degree \(m\) in \(n+2\) variables with real coefficients, and \(h(N,0,0)=a(N,0)=1\). If we replace \(\xi\) by \(\xi+iAsN\) in \eqref{e:realimaginary}, then we get \(p(\xi,s)=h(\xi,s,is)\). This is \eqref{e:sectionparts}, and \eqref{e:section} is the case \(s=1\). Let \((\xi,s,y)\in\RR^{n+2}\) and \(\im t\ne0\). By Lemma~\ref{lem:ab} for the point \((\xi+AyN,s)\) there are \(c_j\ge0\) and \(t_j\in\RR\) with
\[
h(\xi+tN,s,y)=a(\xi+AyN+tN,s)\Bigl(1-y\sum_j\frac{c_j}{t-t_j}\Bigr) .
\]
The first factor is not \(0\). All numbers \((t-t_j)^{-1}\) have imaginary parts with the same sign. So the sum is \(0\) or not real, and the second factor is not \(0\) either. Hence \(h\) is hyperbolic with respect to \((N,0,0)\).

Conversely let \(h\) be as in the theorem, and let \(P\) be the polynomial in \eqref{e:section}. For \(s\ne0\) we have \(s^mP(\xi/s)=h(\xi,s,is)\), and this gives \eqref{e:sectionparts} and \(P_m(\xi)=h(\xi,0,0)\). In particular \(P_m(N)\ne0\). The cone \(\Gamma_h\) is open, and so there is an \(r_0>0\) with \((N,0,-1/r)\in\Gamma_h\) for \(r\ge r_0\). Let \(\xi\in\RR^n\) and \(\im t=-r\le-r_0\). Then \((\xi+tN,1,i)\) has the imaginary part \((-rN,0,1)=-r(N,0,-1/r)\in-\Gamma_h\), and \(P(\xi+tN)=h(\xi+tN,1,i)\ne0\) by (1) in Section~\ref{sec:homogeneous}. For \(\im t=r\ge r_0'\) we use \((N,0,1/r)\in\Gamma_h\) in the same way. So \(P\) is hyperbolic with respect to \(N\).\qed

\section{Terms of lower order}\label{sec:lower}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:lower}}]
(a) Let \(\theta\in\Gamma(P_m,N)\). Since \(\Gamma_h\) is open and contains \((\theta,0,0)\), there is an \(\eps>0\) with
\begin{equation}\label{e:opencone}
(\theta,\im s,\re s)\in\Gamma_h\qquad\text{for all }s\in\CC\text{ with }|s|<\eps .
\end{equation}
Let \(\xi\in\RR^n\) and \(|s|<\eps\). The vector \((\xi+i\theta,s,is)\) has the imaginary part \((\theta,\im s,\re s)\in\Gamma_h\). So \(h\) is not \(0\) at this vector. By \eqref{e:sectionparts} this means that
\[
\sum_{j=0}^ms^{m-j}P_j(\xi+i\theta)\ne0\qquad(|s|<\eps) .
\]
This is a polynomial in \(s\) with the value \(P_m(\xi+i\theta)\) at \(s=0\). So it is \(P_m(\xi+i\theta)\prod_k(1-s/s_k)\) with at most \(m\) zeros \(s_k\), and \(|s_k|\ge\eps\). Hence
\begin{equation}\label{e:epsilon}
|P_j(\xi+i\theta)|\le\binom mj\,\eps^{j-m}\,|P_m(\xi+i\theta)| .
\end{equation}
For \(\theta=N\) this is Svensson's theorem. It remains to show that for the polynomial \(h\) in \eqref{e:defh} the condition \eqref{e:opencone} holds for every \(\eps>0\) with \(\Lambda\eps\le\lambda(\theta)\).

We determine \(h\) at the vectors \((tN,s,y)\). Let \(z_1,\dots,z_m\) be the zeros of \(t\mapsto P(tN)\). By \eqref{e:hyperbolic} we have \(0\le A+\im z_j\le2A\). Let \(u\) be the column with the elements \(u_j=(A+\im z_j)^{1/2}\), and let \(T\) be the \(m\times m\) matrix with the elements \(z_j+iA\) on the diagonal, \(2iu_ju_k\) for \(j<k\) and \(0\) for \(j>k\). Then \(D=T-iuu^*\) is Hermitian, and for every real \(t\) that is not an eigenvalue of \(D\)
\[
P(tN-iAN)=\det(t-T)=\det(t-D)\bigl(1-i\,u^*(t-D)^{-1}u\bigr) .
\]
Here \(\det(t-D)\) and \(u^*(t-D)^{-1}u\) are real. By \eqref{e:realimaginary} for \(s=1\) the first number is \(a(tN,1)\), and \(b(tN,1)=-\det(t-D)\,u^*(t-D)^{-1}u\). So \(a(tN,1)+y\,b(tN,1)=\det(t-D-y\,uu^*)\). Since \(a\) and \(b\) are homogeneous, it follows from \eqref{e:defh} that
\begin{equation}\label{e:determinant}
h(tN,s,y)=\det\bigl(t-sD-y(uu^*-A)\bigr) .
\end{equation}
Let \(s\in\CC\). The Hermitian matrix \((\im s)D+(\re s)(uu^*-A)\) is the imaginary part of \(s(T-iA)\). For \(x\in\CC^m\) with \(|x|=1\) we have
\[
|\langle(T-iA)x,x\rangle|\le\sum_j|z_j||x_j|^2+\sum_{j<k}2u_ju_k|x_j||x_k|\le R+2A\sum_{j<k}2|x_j||x_k|\le R+2(m-1)A=\Lambda .
\]
So the eigenvalues of this Hermitian matrix are at most \(\Lambda|s|\). By \eqref{e:determinant} we get \(h(tN,r\im s,r\re s)\ne0\) for \(t>\Lambda|s|\) and \(0\le r\le1\). Therefore \((tN,\im s,\re s)\in\Gamma_h\) for \(t>\Lambda|s|\).

Now let \(\theta\in\Gamma(P_m,N)\), \(\lambda=\lambda(\theta)\) and \(\Lambda|s|<\lambda\). For \(0\le t<\lambda\) we have \(P_m(\theta-tN)\ne0\). So \(\theta-\lambda N\) belongs to the closure of \(\Gamma(P_m,N)\), and \((\theta-\lambda N,0,0)\) belongs to the closure of \(\Gamma_h\). We have \((\lambda N,\im s,\re s)\in\Gamma_h\). Since \(\Gamma_h\) is an open convex cone, the sum \((\theta,\im s,\re s)\) of these two vectors is in \(\Gamma_h\).

(b) Let \(X=(\xi,0,0)\). By (2) in Section~\ref{sec:homogeneous} for \(P_m\) the polynomial \(t\mapsto P_m(\xi+tN)=h(X+t(N,0,0))\) has a zero of the order \(\mu\) at \(t=0\). By (2) for \(h\) the order of the zero of \(h\) at \(X\) is also \(\mu\). So the expansion of
\[
h(\xi+\eta,s,is)=\sum_{j=0}^ms^jP_{m-j}(\xi+\eta)
\]
in powers of \(\eta\) and \(s\) contains only terms of degree at least \(\mu\). The terms with \(s^j\) show that \(P_{m-j}(\xi+\eta)\) contains only terms of degree at least \(\mu-j\) in \(\eta\).

(c) Let \(h_X\) be the polynomial in (2) for \(h\) and \(X=(\xi,0,0)\). It is homogeneous of degree \(\mu\) and hyperbolic with respect to \((N,0,0)\). Since \(h\) is homogeneous, we have for \(r\to\infty\)
\[
P(r\xi+\eta)=h(r\xi+\eta,1,i)=r^mh\bigl(X+r^{-1}(\eta,1,i)\bigr)=r^{m-\mu}\bigl(h_X(\eta,1,i)+O(1/r)\bigr) .
\]
So the limit exists, and \(P_\xi(\eta)=h_X(\eta,1,i)\). By Theorem~\ref{thm:main} for \(h_X\) this is a hyperbolic polynomial with respect to \(N\), up to a constant factor, and its principal part is
\[
h_X(\eta,0,0)=\lim_{\eps\to0}\eps^{-\mu}h(\xi+\eps\eta,0,0)=\lim_{\eps\to0}\eps^{-\mu}P_m(\xi+\eps\eta) .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:zeros}}]
We may assume that \(P_m(N)=1\). If the numbers \(|t_j-t_j^0|\) are bounded by \(C\), then \(|\im t_j|\le C\), because the \(t_j^0\) are real. Conversely let \(P\) be hyperbolic, and let \(A\), \(a\), \(b\) and \(c\) be as in Section~\ref{sec:proof}. By Lemma~\ref{lem:ab} \(a\) is hyperbolic with respect to \((N,0)\). Let \(\xi\in\RR^n\). By (3) in Section~\ref{sec:homogeneous} the zeros of \(t\mapsto P_m(\xi+tN)=a(\xi+tN,0)\) and the zeros \(s_1,\dots,s_m\) of \(t\mapsto a(\xi+tN,1)\) can be numbered in such a way that the differences are at most \(L\). If the distance of \(t\in\CC\) from all \(s_j\) is larger than \(c\), then \(|b(\xi+tN,1)|<|a(\xi+tN,1)|\) by Lemma~\ref{lem:ab}. So the zeros of the polynomials
\[
a(\xi+tN,1)+i\kappa\,b(\xi+tN,1)\qquad(0\le\kappa\le1)
\]
in \(t\) are contained in the union of the discs \(|t-s_j|\le c\). These polynomials have the degree \(m\) and the leading coefficient \(1\) for all \(\kappa\). Hence the number of the zeros in a connected component of the union does not depend on \(\kappa\). The diameter of a component is at most \(2cm\). For \(\kappa=1\) the polynomial is \(P(\xi-iAN+tN)\) by \eqref{e:realimaginary}. So the zeros of \(t\mapsto P(\xi-iAN+tN)\) and the numbers \(s_j\) can be numbered with differences of at most \(2cm\). This proves the statement with \(C=A+2cm+L\). Here \(c=\sum_ju_j^2\le2mA\) with the numbers \(u_j\) in the proof of Theorem~\ref{thm:lower}(a), and we can take \(L=\Lambda\): by \eqref{e:determinant} for \(y=0\) the vectors \((tN,\pm1)\) with \(t>\Lambda\) belong to \(\Gamma(a,(N,0))\), and the functions \(\lambda_j\) are monotone. So \(C=R+(4m^2+2m-1)A\) is large enough.
\end{proof}

\end{document}